\documentclass[11pt,letterpaper]{amsart}

\usepackage[textwidth=463pt,textheight=660pt,left=77bp,top=85.2bp]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{xcolor,url}
\definecolor{adblue}{rgb}{0,0,0.7}
\definecolor{adpurple}{rgb}{0.36,0,0.36}
\usepackage[colorlinks=true,linkcolor=adblue,citecolor=adblue,
  urlcolor=adpurple]{hyperref}
\hypersetup{pdftitle={Counting standard increasing tableaux},
  pdfauthor={Igor Pak}}
\numberwithin{equation}{section}
\newtheoremstyle{adplain}
  {6pt plus 2pt minus 2pt}{6pt plus 2pt minus 2pt}
  {\itshape}{}{\bfseries}{.}{.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \textnormal{(#3)}}}
\theoremstyle{adplain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\renewcommand{\S}{\ensuremath{\mathsection}}

\title[Counting standard increasing tableaux]{Counting standard increasing tableaux}
\author{Igor Pak}
\address{Department of Mathematics, UCLA, Los Angeles, CA 90095}
\email{pak@math.ucla.edu}
\date{December 1, 2026}

\begin{document}

\begin{abstract}
We give a polynomial-time algorithm for counting standard increasing
tableaux of a given Young diagram, refined by the maximum entry.  The
algorithm combines the classical flagged Jacobi--Trudi identity with
binomial inversion.  This gives a polynomial-time solution to the counting
problem conjectured to be intractable by Morales, Pak and Panova, and
subsequently by Pak.  We also explain how known Grothendieck determinants
give a polynomial-time algorithm for counting standard set-valued
tableaux of skew shape.
\end{abstract}
\maketitle

\section{Introduction}

\subsection{Main result}
Let $\lambda=(\lambda_1,\ldots,\lambda_r)\vdash n$ be a partition of a
positive integer~$n$, so that $\lambda_1\ge\cdots\ge\lambda_r>0$ and
$\lambda_1+\cdots+\lambda_r=n$.  Its \emph{Young diagram} is
\[
 [\lambda]=\{(i,j):1\le i\le r,\ 1\le j\le\lambda_i\},
\]
with rows indexed from top to bottom.  Write $[k]=\{1,\ldots,k\}$ for
$k\ge1$, and $[0]=\varnothing$.

An \emph{increasing tableau} of shape~$\lambda$ is a filling of
$[\lambda]$ by positive integers which strictly increase from left to
right in every row and from top to bottom in every column.  It is
\emph{standard increasing}, or \emph{gapless}, if its set of entries
is~$[k]$ for some~$k$.  Repeated entries are allowed.  Let $g^\lambda_k$
be the number of standard increasing tableaux of shape~$\lambda$ with
maximum entry~$k$, and put
\[
 g^\lambda=\sum_{k=1}^{n}g^\lambda_k.
\]
The upper limit is~$n$, since every label must occur in at least one cell.
In particular, $g^\lambda_n$ is the number of ordinary standard Young
tableaux of shape~$\lambda$.

We regard $\lambda$ as given by its Young diagram, or equivalently by
its parts in unary.  Thus polynomial time means polynomial in~$n$;
the answers are written in binary.
To our knowledge, the following result is new.  Its two ingredients are
known and are recalled below.

\begin{theorem}\label{thm:main}
Given $\lambda\vdash n$ with $r$ parts, all the numbers
$g^\lambda_1,\ldots,g^\lambda_n$ and their sum $g^\lambda$ can be
computed in polynomial time.  The algorithm uses
$O(nr^3+n^2)$ arithmetic operations on integers with $O(n^2)$ bits.
\end{theorem}

Theorem~\ref{thm:main} overturns the conjectured intractability of this
counting problem in~\cite[\S7.10]{MPP22}
and~\cite[\S13.4, item~(12)]{Pak24}.  We give the algorithm and its
proof in Section~2.

\subsection{Background}
Thomas and Yong~\cite[\S1.3]{TY11} asked for efficient algorithms for
counting increasing tableaux with bounded entries.  Chan, Haddadan,
Hopkins and Moci~\cite[\S3.1]{CHHM17} explained how to compute these
numbers by combining a classical plane-partition determinant with
order-polynomial reciprocity.  They credit Richard Stanley for this
observation.  Mandel and Pechenik~\cite[Prop.~4.2]{MP18} gave the
label-compression bijection relating bounded and gapless tableaux.

The determinant and label-compression ingredients are therefore known.
We have not found the polynomial-time conclusion of
Theorem~\ref{thm:main} stated in the literature.  For clarity, we derive
the bounded count directly from the flagged Jacobi--Trudi
identity~\cite{Wac85}, and then apply binomial inversion.  Both steps are
elementary once the classical determinant is available.

\section{The algorithm}

We first count increasing tableaux with entries in $[m]$, allowing some
labels to be absent.  We then recover the gapless counts from these
numbers by binomial inversion.

\subsection{Bounded entries}
For $m\ge0$, let $D_\lambda(m)$ be the number of increasing tableaux
of shape~$\lambda$ with entries in~$[m]$.  Put
\[
 H_\lambda=\max_{1\le i\le r}(\lambda_i+i-1).
\]
Every increasing tableau satisfies $A(i,j)\ge i+j-1$, and the filling
$A(i,j)=i+j-1$ attains this bound.  Thus
$D_\lambda(m)=0$ for $m<H_\lambda$.

\begin{lemma}\label{lem:det}
For every integer $m\ge H_\lambda$, we have
\begin{equation}\label{eq:det}
 D_\lambda(m)=
 \det_{1\le i,j\le r}
 \left[\binom{m-i+j}{\lambda_i-i+j}\right].
\end{equation}
Here a binomial coefficient with negative lower index is zero.
\end{lemma}

\begin{proof}
A \emph{semistandard Young tableau} has positive integer entries,
weakly increasing rows and strictly increasing columns.  Given an
increasing tableau~$A$ counted by $D_\lambda(m)$, define
\begin{equation}\label{eq:bijection}
 T(i,j)=A(i,j)-j+1.
\end{equation}
Then $T$ is semistandard: subtracting successive column indices changes
strict row increase into weak row increase, while preserving strict
column increase.  Its entries are positive because $A(i,j)\ge j$.
Since the last entry in row~$i$ is at most $m-\lambda_i+1$, weak row
increase gives the same upper bound for every entry in that row.

Conversely, let $T$ be semistandard with entries in row~$i$ at most
$b_i:=m-\lambda_i+1$.  Then $A(i,j)=T(i,j)+j-1$ is increasing in
both directions, and
\[
 A(i,j)\le m-\lambda_i+j\le m.
\]
Thus~\eqref{eq:bijection} is a bijection with the semistandard tableaux
having row bounds $b_1\le\cdots\le b_r$.

For positive weakly increasing row bounds $b_i$, the flagged
Jacobi--Trudi identity~\cite[Thm.~1.3]{Wac85}, evaluated with every
variable equal to~$1$, counts these tableaux by
\[
 \det_{1\le i,j\le r}
 \left[
   \binom{b_i+\lambda_i-i+j-1}{\lambda_i-i+j}
 \right].
\]
Substituting $b_i=m-\lambda_i+1$ gives~\eqref{eq:det}.
\end{proof}

\subsection{Removing gaps}
Set $g^\lambda_0=0$.  The following identity is the counting form of
the bijection in~\cite[Prop.~4.2]{MP18}:
\begin{equation}\label{eq:transform}
 D_\lambda(m)=\sum_{k=0}^{n}\binom{m}{k}g^\lambda_k
 \qquad(m\ge0).
\end{equation}
Indeed, take a tableau counted by $D_\lambda(m)$ and list its distinct
entries as $a_1<\cdots<a_k$.  Replacing $a_i$ by~$i$ gives a unique
gapless tableau with maximum~$k$.  Conversely, a gapless tableau with
maximum~$k$ and a $k$-element subset of~$[m]$ uniquely determine the
original tableau.  This proves~\eqref{eq:transform}.

Binomial inversion now gives
\begin{equation}\label{eq:inverse}
 g^\lambda_k=
 \sum_{m=0}^{k}(-1)^{k-m}\binom{k}{m}D_\lambda(m)
 \qquad(0\le k\le n).
\end{equation}
Thus only the $n+1$ values $D_\lambda(0),\ldots,D_\lambda(n)$ are
needed.  Equivalently, one can recover the answers successively from
\begin{equation}\label{eq:recursion}
 g^\lambda_k=D_\lambda(k)-
 \sum_{j=0}^{k-1}\binom{k}{j}g^\lambda_j.
\end{equation}

\subsection{Running time}
We now prove Theorem~\ref{thm:main}.  Precompute all binomial
coefficients with upper index at most~$2n$ by Pascal's recurrence,
using $O(n^2)$ additions.  For $0\le m\le n$, set $D_\lambda(m)=0$
when $m<H_\lambda$ and otherwise evaluate~\eqref{eq:det} by
fraction-free Gaussian elimination.  There are at most $n+1$
determinants of size $r\times r$, requiring $O(nr^3)$ arithmetic
operations.  Formula~\eqref{eq:recursion} takes another $O(n^2)$
operations, after which we sum the answers.

Every matrix entry in~\eqref{eq:det} is at most~$2^{2n}$ and hence
has $O(n)$ bits.  A minor of order~$s\le r$ has absolute value at
most $s!\,2^{2ns}$, so all minors have $O(n^2)$ bits.  Fraction-free
elimination, with row interchanges when necessary, therefore uses
integers with $O(n^2)$ bits.  Finally,
$D_\lambda(m)\le n^n$ for $m\le n$, and $g^\lambda\le n^n$ because
every gapless tableau is a filling by labels in~$[n]$.  The products
and sums in~\eqref{eq:recursion} consequently have $O(n\log(n+1))$ bits.
This proves the stated operation count and polynomial bit complexity.
\hfill$\square$

\section{An example}

The example $D_{(4,2,1)}(7)=1337$ appears
in~\cite[\S1.3]{TY11}.  Our determinant gives
\[
 D_{(4,2,1)}(7)=
 \det\begin{pmatrix}
  35&56&84\\
  6&21&56\\
  0&1&7
 \end{pmatrix}
 =1337.
\]
Here $H_{(4,2,1)}=4$, and the bounded counts are
\[
 \bigl(D_{(4,2,1)}(4),D_{(4,2,1)}(5),
       D_{(4,2,1)}(6),D_{(4,2,1)}(7)\bigr)
 =(5,58,335,1337).
\]
Applying~\eqref{eq:recursion} gives
\[
 \bigl(g^{(4,2,1)}_4,g^{(4,2,1)}_5,
       g^{(4,2,1)}_6,g^{(4,2,1)}_7\bigr)
 =(5,33,62,35),
 \qquad g^{(4,2,1)}=135.
\]
The last entry is the number of ordinary standard Young tableaux of
shape~$(4,2,1)$.

\section{A remark on elegant fillings}

For partitions $\mu\subseteq\lambda$, the \emph{skew shape}
$\lambda/\mu$ is the set difference $[\lambda]\setminus[\mu]$.
An \emph{elegant filling} of $\lambda/\mu$ is a filling by positive
integers, weakly increasing along rows and strictly increasing down
columns, whose entries in row~$i$ are at most~$i-1$.
Following~\cite[\S2.6]{CCPS26}, denote their number by
$g^*_{\lambda,\mu}$.  These numbers are the coefficients in the Schur
expansion of the dual stable Grothendieck functions;
see~\cite[Thm.~9.8]{LP07}.

The empty shape has one filling.  For $\lambda\ne\varnothing$, put
$r=\ell(\lambda)$ and pad $\mu$ with zeros.  If $\lambda_1>\mu_1$,
then $g^*_{\lambda,\mu}=0$, since the first row cannot be filled.
If $\lambda_1=\mu_1$, then
\begin{equation}\label{eq:elegant-det}
 g^*_{\lambda,\mu}
 =\det_{2\le i,j\le r}
   \left[\binom{\lambda_i-\mu_j+j-2}{i-2}\right].
\end{equation}
Here $\binom ab=0$ unless $0\le b\le a$, and the empty determinant
is~$1$.  Formula~\eqref{eq:elegant-det} is a classical flagged
Jacobi--Trudi specialization~\cite[\S3]{Wac85}.  It also follows from
Morales--Zhu~\cite[Thm.~1.2 and \S4.2]{MZ22}: deleting the empty first
row changes our row bound $i-1$ into the bound~$i$ in their
Definition~4.10.  Thus these numbers admit a polynomial-time algorithm,
even when the partition parts are written in binary.  Indeed, the
lower binomial indices are at most $r-2$, so both the matrix entries
and its determinant can be computed in polynomial bit complexity.

Chan, Chen, Pak and Soskin~\cite[Lem.~10.2]{CCPS26} prove that these
numbers are \emph{log-supermodular}: for $\mu\subseteq\lambda$ and
$\rho\subseteq\nu$,
\begin{equation}\label{eq:elegant-supermodular}
 g^*_{\lambda,\mu}\,g^*_{\nu,\rho}
 \le
 g^*_{\lambda\vee\nu,\,\mu\vee\rho}\,
 g^*_{\lambda\wedge\nu,\,\mu\wedge\rho}.
\end{equation}
Here $\vee$ and $\wedge$ denote coordinatewise maximum and minimum,
after padding all partitions to a common length.  The counts are also
invariant under a common horizontal translation of the outer and
inner shapes.  Together, these properties imply their \emph{midpoint
log-concavity}:
\begin{equation}\label{eq:elegant-concavity}
 g^*_{\lambda,\mu}\,g^*_{\nu,\rho}
 \le
 g^*_{\lceil(\lambda+\nu)/2\rceil,\,
       \lceil(\mu+\rho)/2\rceil}\,
 g^*_{\lfloor(\lambda+\nu)/2\rfloor,\,
       \lfloor(\mu+\rho)/2\rfloor}.
\end{equation}
Rounding is coordinatewise.  To see this implication, fix the common
length and extend the count by horizontal translation to pairs of
weakly decreasing integer sequences, with each inner part at most the
corresponding outer part, and by zero to all other pairs.
Apply~\cite[Thm.~4.4]{Spe26} to $-\log g^*$,
with $-\log 0=+\infty$.  In particular, the numbers are log-concave
along every integer arithmetic progression of pairs of partitions
for which the skew shapes are defined.

\section{Standard set-valued tableaux}\label{sec:set-valued}

Set-valued tableaux were introduced by Buch~\cite{Buc02} in his
$K$-theoretic Littlewood--Richardson rule.  They give another application
of determinantal identities to exact counting.

\subsection{The counting formula}
Let $\sigma=\lambda/\mu$ be a nonempty skew shape with $n$ cells, and
let $N\ge n$.  A \emph{standard set-valued tableau} of shape~$\sigma$
is an assignment of a nonempty set to each cell, such that the cell
sets partition~$[N]$ and every entry of a cell is smaller than every
entry of its right or lower neighbor, whenever that neighbor belongs
to~$\sigma$.  Denote the number of these tableaux by $F_\sigma(N)$.
When $N=n$, these are ordinary standard Young tableaux.

Delete empty rows and columns, and retain the notation $\lambda/\mu$
for the resulting skew shape.  This preserves the filling conditions.
Let $r$ be the number of remaining rows, and pad $\mu$ with zeros.
Then $\lambda_i>\mu_i$ for $1\le i\le r$, and $r,\lambda_1\le n$.
Normalization takes polynomial time in the original shape description.
We use the convention $\binom ab=0$ unless $0\le b\le a$, including
when the upper index is negative, and write $[z^N]$ for coefficient
extraction.

\begin{theorem}\label{thm:svt-det}
For every normalized nonempty skew shape $\lambda/\mu$ with $n$ cells
and $r$ rows, and every integer $N\ge n$, we have
\begin{equation}\label{eq:svt-det}
 F_{\lambda/\mu}(N)
 =N!\,[z^N]\det_{1\le i,j\le r}
 \left[\sum_{q=0}^{N}
 \binom{q+i-j-1}{\lambda_i-\mu_j-1}\frac{z^q}{q!}\right].
\end{equation}
\end{theorem}

For a single row of $n$ cells, this gives
$F_{(n)}(N)=\binom{N-1}{n-1}$, as expected by cutting~$[N]$ into
$n$ nonempty consecutive intervals.

\begin{corollary}\label{cor:svt-complexity}
Let $\sigma$ be a normalized nonempty skew shape with $n$ cells and
$r$ rows, and let $N\ge n$ be given in unary.  The number $F_\sigma(N)$
can be computed using $O(r^3N^2)$ arithmetic operations on integers
with $O(rN\log(N+1))$ bits.  In particular, the algorithm has bit
complexity polynomial in $n+N$.
\end{corollary}

\subsection{Relation to the literature}
We sketch a derivation of Theorem~\ref{thm:svt-det} from Matsumura's determinant
for flagged skew Grothendieck polynomials~\cite[Thm.~4]{Mat19}.
Use his unsigned specialization $\beta=1$, with the same alphabet in
every row, and let the alphabet grow.  The resulting symmetric series
$G_\sigma(x)$ enumerates semistandard set-valued tableaux: the maximum
entry in a cell is at most the minimum entry to its right, and is
strictly smaller than the minimum entry below it.  Each occurrence of
a label~$a$ contributes a factor~$x_a$.  Thus the squarefree coefficient
$[x_1\cdots x_N]G_\sigma(x)$ is precisely~$F_\sigma(N)$.

For the power sums $p_k=\sum_a x_a^k$, the \emph{exponential
specialization} $p_1\mapsto z$, $p_k\mapsto0$ for $k>1$ therefore gives
\[
 \operatorname{ex}(G_\sigma)
 =\sum_{M\ge0}F_\sigma(M)\frac{z^M}{M!}.
\]
Here $F_\sigma(M)=0$ for $M<n$.  Under this specialization, the
one-row functions in Matsumura's determinant become
\[
 R_k(z)=
 \begin{cases}
 \displaystyle\sum_{q\ge k}\binom{q-1}{k-1}\frac{z^q}{q!},&k>0,\\[2mm]
 (-1)^{-k},&k\le0.
 \end{cases}
\]
Substitution into that determinant, followed by Vandermonde's
binomial identity, gives the infinite series whose degree-$N$
truncations form the matrix in~\eqref{eq:svt-det}.  The terms with
nonpositive indices supply the constant terms.  Truncating each entry
preserves the desired coefficient, giving Theorem~\ref{thm:svt-det}.

There is also a route through Anderson--Chen--Tarasca~\cite{ACT22}.
Their Theorem~A expresses a Brill--Noether Euler characteristic as a
sum of weighted determinants.  Corollary~5.3 identifies the
one-pointed Euler characteristic with the straight-shape set-valued
count, up to sign; Chan--Pflueger~\cite[Rem.~3.8]{CP21} give the skew
interpretation.  Multilinearity repackages the sum as a coefficient
of a single determinant, giving another expression for the same count.
These are existing enumerative identities.  Corollary~\ref{cor:svt-complexity}
is an algorithmic consequence, not a complexity statement made
in~\cite{ACT22}.

\subsection{The algorithm and the counting questions}
We explain the bound in Corollary~\ref{cor:svt-complexity}.  Let $B_{ij}(z)$
denote the $(i,j)$ entry of the matrix in~\eqref{eq:svt-det}, and put
$D=N!$ and $P(z)=\det[D B_{ij}(z)]$.  The entries are integer
polynomials of degree at most~$N$, and $\deg P\le rN$.  Evaluate this
determinant at $0,1,\ldots,rN$ and interpolate to recover $[z^N]P(z)$.
The answer is
\[
 F_{\lambda/\mu}(N)=\frac{[z^N]P(z)}{(N!)^{r-1}}.
\]
The required binomial coefficients can be precomputed in $O(N^2)$
additions.  Horner evaluation of all matrix entries at the $rN+1$
points uses $O(r^3N^2)$ arithmetic operations.  The determinants use
$O(r^4N)$ operations by fraction-free elimination, and Newton
interpolation uses $O(r^2N^2)$ operations.  Since $r\le n\le N$, the
total is $O(r^3N^2)$.

Each coefficient of $D B_{ij}$ is at most $N!\,2^{N+r}$ in absolute
value, so the evaluated entries have $O(N\log(N+1))$ bits.
Fraction-free elimination uses integers with $O(rN\log(N+1))$ bits.
For Newton interpolation, clearing denominators by $(rN)!$ keeps all
intermediate integers within the same bit bound; the final divisions
are exact.  This gives the stated bit complexity.

The parameter~$N$ is measured by its value, or equivalently is given
in unary.  A bound polynomial in $\log N$ would be impossible in
general because of the output length.  For example,
$F_{(2,1)}(N)=2^N-2N$ for $N\ge3$.

This answers the polynomial-time counting question of
Monical--Pankow--Yong~\cite[Problem~3]{MPY22} and gives an algorithm
for the ordinary set-valued tableaux discussed
in~\cite[\S5.7]{HMPSW23}.  The bijection in~\cite[Thm.~4.10]{HMPSW23}
also transfers the algorithm to the particular marked shifted shapes
corresponding there to staircase-minus-rectangle shapes.

\textcolor{blue}{
\subsection*{AI disclaimer}
Except for this disclaimer,
this paper is fully written by ChatGPT-6 Pro in response to a single
prompt.  The author made no mathematical contribution to the paper,
made no effort to check the validity of the results, and takes
no credit for obtaining them.
}

\end{document}